\documentclass[11pt,a4paper]{article}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=29mm]{geometry}
\usepackage{microtype}
\usepackage{hyperref}
\newtheorem{thm}{Theorem}

\author{Hsi-Che Zhou\\{\small Manuscript for independent review}}
\date{December 31, 2026}
\title{Mixed branching minimizes independent-set costs\\ in three families of rooted trees}
\begin{document}\maketitle
\begin{abstract}
We study mixed branching in three explicitly specified families of rooted trees, for the uniform mean independent-set size $\mu$ and independence number $\alpha$. For $c\in[.473282033,.473282034]$, the unique minimizers of $F_c=\mu-c\alpha$ under two boundary conditions have multiplicity lists $(7,7,7,8)$ and $(1,1,7)$, respectively. Under a third boundary condition the unique minimizer of $\mu/\alpha$ has list
\[
 I_*=(10,10,10,10,10,9,9),
\]
and its ratio is smaller than the best constant-list ratio by more than $10^{-7}$. Simultaneous exchange inequalities and exact enumeration reduce the unbounded searches to finite ranges. These results disprove local equal-branching and consecutive-integer restrictions in the stated families, without excluding globally extremal homogeneous sequences.
\end{abstract}
\section{Three boundary conditions}
Write $R$ for adding a parent to a list of rooted trees, and $R_k(U)$ for doing so with $k$ copies of $U$. Define
\[
 l=R(),\quad W=R(R(l,R(R(l,l)))),\quad V=R_3(W),\quad A_k=R_k(V).
\]
For a nonempty multiset $I$ of positive integers consider $T_E(I)=R(E,(A_k)_{k\in I})$. Colour the final root $B$ and alternate colours $A,B$. Every $B$ has an $A$ child in all examples below. Matching each to one child proves $\alpha=|A|=n_E+\sum_{I}(15k+1)$, where $n_E$ counts $A$ vertices in $E$. Let $\mu$ be the uniform mean independent-set size \cite{A} and $F_c=\mu-c\alpha$.
\begin{thm}
For every $c\in[.473282033,.473282034]$ the following are unique minimizers of $F_c$ up to permutation.
\[
\begin{array}{c|c|c}
 E& n_E &I\\\hline
 R(R(l))&2&(7,7,7,8)\\
 R(R(R_6(R(l))))&8&(1,1,7)
\end{array}
\]
For $E=R_6(R(l,l))$ the unique minimum of $\mu/\alpha$ occurs at $I=(10,10,10,10,10,9,9)$. The optimum among constant lists is eight tens and exceeds the unrestricted family minimum by more than $10^{-7}$.
\end{thm}
The interval contains the lower forest endpoint bounded in our companion paper on polyhedral certificates. These examples constrain possible local replacement rules. They do not exclude a homogeneous sequence approaching the global endpoint.
\section{Exchange in a common environment}
Write $t$ for root absence and $d$ for the mean minus the mean with root forbidden. Put $x=\mu-c|A|$. For children indexed by $i$ conditioning gives
\[
 t=(1+\prod_i t_i)^{-1},\quad d=(1-t)(1-\sum_i d_i),\quad
 x=\sum_i x_i+d-c{\bf1}_A .
\]
Set $u=t_V$, $a=-d_V$, $s=u^k$. Then
\[
 t_k=(1+s)^{-1},\quad d_k=(1+ka)s/(1+s),\quad x_k=kx_V-c+d_k.
\]
For a sublist $J$ write $t_J$ for the product and $X_J,d_J$ for sums, $Z_J=X_J-d_J$. With $q=t_Et_I$, $D=q(1-d_E-d_I)/(1+q)$ we have $F_c=x_E+X_I+D$. Replacing $J$ by $K$ with $b=t_K/t_J$ gives by subtraction
\[
 (1+bq)\Delta F=X_K-X_J+bq(Z_K-Z_J)+(b-1)D.
\]
Thus each permitted exchange imposes a half-plane on the same $(q,D)$.

For the second boundary condition $.849<u<.85$, $0<a<.046$, $x_V>.026$ and $d_E<.2$. If $k\ge19$ and $D\le0$, deletion strictly improves the score since the right side is
$-x_k-q(1+s)(kx_V-c)+sD<0$. A singleton list here has $D>0$ since $d_k<1/2$ for $k\ge19$. If $D>0$ replace $k$ by $k-1$. Writing $s'=u^{k-1}$, multiplying the right side by $1+s'$ gives
\[
 -(1+s'+q(1+s))x_V+(s'-s)(1+ka)/(1+s)-s'a-(s'-s)D.
\]
This is negative since $u^{k-1}(1-u)(1+ka)<.026$ at 19 and decreases thereafter. These improvements terminate by decreasing the sum of indices.

For $1\le k\le18$ we have $t_k<.95$, $d_k<.5$, $x_k>.027$. At length $m\ge60$ the cost above $x_E$ is at least $m(.027-.047/2)>.039$ since $.95^{60}<.047$. The candidate costs less than $.039$ above $x_E$. For every pair $J$ of indices differing by at least two, test replacement by one retained index and any index from 1 through 19, and also by $(5,5),(1,7),(4,5)$. Relax $X_K-X_J$ to its larger endpoint value and use $0\le q\le t_J$. For $b\ne1$ compare every resulting lower bound on $D$ to every upper bound. Intersecting the resulting intervals in $q$ leaves exactly
\[
 (1,5),(1,6),(1,7),(1,8),(1,9).
\]
Hence it suffices to enumerate multisets on consecutive pairs or on $\{1,k,k+1\}$ for $5\le k\le8$. The file \texttt{Forest\_exchange.py} checks these comparisons and finds only $(1,1,7)$ at or below its cost at either endpoint. Every fixed competitor has affine cost difference, proving the interval assertion.
\section{Two further exhaustive comparisons}
For the first boundary $t_E=3/5$, $d_E=1/3$. The list of four sevens has cost below $x_E+.021$, exceeding that of the proposed optimum by between $.0000862$ and $.0001$. All $x_k>.021$ and $d_k<2/3$. For $k\ge15$, $x_k-3d_k/8>.005$ by direct checks through 18 and $19x_V-c>.021$ thereafter. For such a branch, if $2/3-d_{I\setminus\{k\}}\ge0$, a nonsingleton has cost above $x_E+.021$ using $q/(1+q)\le3/8$. A singleton does too by $d_k<2/3$. Otherwise removal decreases cost by more than $.005$ since the remaining negative term receives increased weight. By descent it suffices to consider $k\le14$. Then $t_k<.907$, $d_k<.5$, and $m\ge32$ implies $q<.03$, excluding these lengths by $m(.021-.015)>.021$.

For the ratio comparison use $c$ equal to the candidate ratio separately in each class. The two independence numbers are 1040 and 1221. Here $x_E>0$, $d_E<1$, $x_V>.025$ and $19x_V>c$. For $k\ge17$, $x_k>d_k/2$ by checking 17 and 18 and using the formula thereafter. All $x_k>0$. With $1-d_E-d_{I\setminus\{k\}}\ge0$ the score is positive. Otherwise removing this branch strictly improves it. In the constant class with $k\ge17$ positivity follows directly by summing $x_k-pd_k>0$ with $p=q/(1+q)$. For $k\le16$, $t_k<.931$, $d_k<.5$, $x_k>.015$ and $.931^{50}<.03$, excluding $m\ge50$.

\paragraph{Verification of the finite ranges.}
The files \texttt{Forest\_cost.py} and \texttt{Forest\_ratio.py} enumerate nonincreasing lists. For a partial list $J$ with $h$ entries still to choose from $1,\ldots,j$, let $P$ bound the final occupancy from above using $q\le t_Et_Jt_j^h$. A valid lower bound above $x_E$ is
\[
 X_J+P\min(0,1-d_E-d_J)+h\min_{k\le j}(x_k-Pd_k).
\]
The zero in this expression is necessary when only an upper occupancy estimate is used. Products and responses are rounded upwards and costs and $1-d_E$ downwards at scale $10^{15}$. Surviving complete lists are tested as exact fractions. The first comparison visits 25224 nodes per endpoint and retains precisely the two stated lists at or below the four-sevens threshold. The two ratio searches visit 216154 and 216819 nodes and each retains just the proposed equality case. Independent integer counting by root status verifies both ratios, approximately $.4733690638165916$ and $.4733691658405688$. The exact subtraction in the checker proves the claimed gap.
\section*{AI assistance and verification status}
The human contributor directed problem selection, research objectives, and methodological choices. ChatGPT was extensively used for mathematical exploration, proof development, computational checks, literature exploration, and manuscript drafting. The exchange identities, infinite-range cutoffs, and exact enumeration certificates have not been independently verified by a human expert. No claim of complete human understanding, independent human verification, or established priority is made.

\end{document}